\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-tree shortfall and the Matthews-Sumner conjecture on Hamiltonicity of 4-connected claw-free graphs},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Pet}{\mathsf{P}}
\newcommand{\Odd}{\operatorname{Odd}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\ex}{\varepsilon}
\newcommand{\core}{V_0}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\QQ}{\mathcal{Q}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\YY}{\mathcal{Y}}
\newcommand{\poss}{\operatorname{Possible}}
\newcommand{\inc}{\operatorname{Include}}
\newcommand{\rowname}[1]{\textup{\texttt{#1}}}
\title{Two-tree shortfall and the Matthews--Sumner conjecture on Hamiltonicity of 4-connected claw-free graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A graph is collapsible if every even vertex set occurs as the odd-degree set of a connected
spanning subgraph. It is reduced if it contains no nontrivial collapsible subgraph. We prove
that the Petersen graph is the unique connected reduced graph of minimum degree at least three
that needs exactly three additional edges for two edge-disjoint spanning trees. This establishes
Catlin's Conjecture~4 as recorded by Chen, Chen and Lu. The computer-assisted step concerns
changes of labels on trees with at most seven named leaves, independent of the order of the
input graph.

For the Matthews--Sumner conjecture on Hamiltonicity of $4$-connected claw-free graphs, we
consider $3$-edge-connected reduced graphs in which every three-edge cut isolates a vertex. A
cover is a connected even subgraph omitting only an independent set of cubic vertices. We show
that every minimum-order counterexample to the cover formulation in this class excludes the
Petersen graph as a subgraph. When five additional edges are needed for two edge-disjoint
spanning trees, a square-free graph in this class has a cover missing at most one vertex if it
contains the Petersen graph or has a cut of size at most four with at least four vertices on
each shore.
\end{abstract}

\noindent\textit{Keywords.} Collapsible graph, Petersen graph, spanning tree, dominating closed
trail, claw-free graph.

\section{Introduction}

The Petersen graph has no Hamilton cycle, yet its line graph is Hamiltonian. A nine-cycle in the
Petersen graph meets every edge, so the remaining edges can be inserted at visits to their
endpoints to give the required cyclic order. This example illustrates the distinction between
visiting every vertex and meeting every edge. It also illustrates an obstruction to prescribing
degrees modulo two. In the Petersen graph every nonempty even set occurs as the odd-degree set
of a connected spanning subgraph, but the empty set does not.

Two edge-disjoint spanning trees suffice for every even prescription. One keeps the first tree
for connectivity and uses edges of the second to correct parities. Catlin's reduction method
contracts subgraphs that already permit every prescription. Our first result identifies the
unique reduced graph of minimum degree at least three lying exactly three edges short of two
edge-disjoint spanning trees.

All graphs are finite, undirected and loopless. We allow parallel edges, count them with
multiplicity and discard loops under identification. For a subgraph $L$ write $\Odd(L)$ for its
set of odd-degree vertices. A set is \emph{even} if its cardinality is even. A graph is
\emph{even} if all its degrees are even. A graph $H$ is \emph{collapsible} if for every even
$O\subseteq V(H)$ there is a connected spanning subgraph $L$ with $\Odd(L)=O$. A graph is
\emph{reduced} if it contains no collapsible subgraph on at least two vertices. Singletons are
connected, even and collapsible. Let $F(H)$ be the minimum number of edges, allowing parallel
copies, whose addition gives two edge-disjoint spanning trees. We call $F(H)$ the \emph{two-tree
shortfall}. Write $\Pet$ for the Petersen graph.

\begin{theorem}[Classification, computer-assisted]\label{th:main}
Let $H$ be connected and reduced, with minimum degree at least three. Then
\[
                       F(H)=3\quad\Longleftrightarrow\quad H\cong\Pet .
\]
\end{theorem}

Catlin's Conjecture~4 \cite{double}, in the form given as Conjecture~A by Chen, Chen and Lu
\cite{CCL}, asks for the forward implication for nontrivial $3$-edge-connected reduced graphs.
The minimum degree hypothesis in Theorem~\ref{th:main} suffices. Together with the
classification through shortfall two of Catlin, Han and Lai \cite{CHL}, the theorem has the
following consequence.

\begin{corollary}\label{cor:three}
A $3$-edge-connected graph of shortfall at most three is collapsible or reduces to $\Pet$ by
contraction of collapsible subgraphs. If every three-edge cut has a singleton shore, the second
alternative forces the graph itself to be $\Pet$.
\end{corollary}

\subsection{Covers and Hamilton cycles}

The conjecture of Matthews and Sumner \cite{MS,survey} states that every $4$-connected claw-free
graph is Hamiltonian. Here the graph is simple, has at least five vertices, remains connected
after deleting at most three vertices and has no induced $K_{1,3}$. To describe the associated
roots, we use the cut condition
\begin{equation}\label{eq:A1}
\begin{gathered}
\text{Every edge cut has size at least three, and every edge cut}\\
\text{of size three has a singleton shore.}
\end{gathered}\tag{A1}
\end{equation}
A cut separates two nonempty complementary vertex sets, its \emph{shores}. A \emph{reduced root}
will mean a nonsingleton connected reduced graph satisfying \eqref{eq:A1}. A vertex of degree
three is \emph{cubic}. A \emph{cover} of $H$ is a connected even subgraph $L$ for which
$V(H)\setminus V(L)$ is an independent set of cubic vertices of $H$. We call these vertices
\emph{omissions}. Write $\mu(H)$ for the minimum number of omissions, with value $+\infty$ if
there is no cover.

The Matthews--Sumner conjecture is equivalent to the assertion that every reduced root has a
cover. We give the reduction in Section~\ref{sec:roots}. In particular the requirement to visit
every vertex of degree at least four has a concrete origin. In a line graph a pendant edge of
the root can force a visit to its nonpendant end.

\begin{theorem}\label{th:minimal}
If some reduced root has no cover, then every such root of minimum order contains no subgraph
isomorphic to $\Pet$.
\end{theorem}

\begin{theorem}\label{th:five}
Let $H$ be a square-free reduced root with $F(H)=5$. Each of the following implies $\mu(H)\le 1$.
\begin{enumerate}
\item $H$ contains a copy of $\Pet$.
\item Some cut of size at most four has at least four vertices on each shore.
\end{enumerate}
In the first case, if every vertex of the copy has an exterior edge, then $\mu(H)=0$. In the
second case one shore induces $\Pet$, and all endpoints of the cut can be visited.
\end{theorem}

Here a square is a cycle of length four. Theorem~\ref{th:minimal} has no girth or shortfall
hypothesis. Its proof in Section~\ref{sec:replace} uses a replacement by two vertices when all
ten vertices of a Petersen copy have exterior edges. In that case contraction to one vertex
might leave us with an empty parity prescription inside the copy and no vertex eligible for
omission. The two vertices ensure that an exterior path can join two disjoint pentagons. This
argument is independent of the computer-assisted classification. In Section~\ref{sec:five} the
cut assertion of Theorem~\ref{th:five} follows from the classification by identifying a Petersen
shore. The general cover problem at shortfall five and the unrestricted Matthews--Sumner
conjecture remain open here.

\subsection{The parity problem behind the classification}

For a nonempty vertex set $X$ put
\[
 f_H(X)=2|X|-2-e_H(X),\qquad f(H)=f_H(V(H)),
\]
where $e_H(X)$ counts induced edges. We omit the subscript when it is clear. The distinction
between $f$ and $F$ matters after identifications. They agree on reduced graphs. The density
hypothesis used in the main argument is
\begin{equation}\label{eq:B1}
                    f_H(X)\ge 3\qquad (|X|\ge 4).                 \tag{B1}
\end{equation}

\begin{theorem}[Parity theorem, computer-assisted]\label{th:parity}
Suppose $H$ is simple and connected, has minimum degree at least three and girth at least five,
satisfies \eqref{eq:B1}, and has $f(H)=3$. Then $H$ is collapsible or $H\cong\Pet$.
\end{theorem}

Prior work on shortfall three includes the complementary trees and exchanges of Catlin and Lai
\cite[Theorems 2.1 and 2.3, Lemma 3.4]{CL}, the square analysis of Chen, Chen and Lu \cite[Lemma
2.1 and Theorem 3.1]{CCL}, and classifications for small orders \cite{small}. Li, Lei, Lai and
Zhang \cite{eleven} characterized the existence of a spanning connected even subgraph in
$3$-edge-connected graphs with at most eleven cuts of size three. In Theorem~\ref{th:parity} the
number of such cuts is ten plus the total excess of degrees above four, as we show below. Our
argument imposes no upper bound on this excess and treats all even targets $O$, including
nonempty ones. Realizing only the empty target would leave open the possibility of a reduced
graph with a spanning connected even subgraph.

The edge count $2|V(H)|-5$ is exactly the sum of the sizes of a spanning tree $B$ and a tree $T$
on all but three vertices. After the reduction facts in Section~\ref{sec:prelim},
Section~\ref{sec:triples} gives three ways to choose the excluded triple. After parity
correction in $B$, the tree $T$ connects the remaining vertices. In Section~\ref{sec:local} we
show how to attach the excluded vertices by changing the correction along at most three
fundamental cycles. The key step is to choose the partition before correcting parity. An
extremal choice restricts the order of the labels along paths in $T$. Section~\ref{sec:verify}
verifies the resulting finite assertion, with complete source in Appendix~\ref{app:source}.
Section~\ref{sec:global} chooses a suitable configuration for each target and proves the
classification.

\section{Reduction, density and the Petersen graph}\label{sec:prelim}

\subsection{Parity under contraction}

We use Catlin's reduction method \cite{reduction}. Call a subgraph chosen to realize specified
parities a \emph{selection}. For edge sets, symmetric difference preserves a prescribed odd set
whenever the toggled set is even. In a tree each even set is the odd set of a unique subset of
edges. Decide at a leaf whether to include its edge, toggle the prescription at its neighbor if
the edge is taken, and delete the leaf. The final singleton has even prescription. The same
argument applies in each component of a forest.

Suppose a collapsible subgraph on $W$ has been contracted to $w$. A connected selection visiting
$w$ can be expanded to visit all of $W$. In fact, let $I\subseteq W$ be the set receiving an odd
number of selected exterior incidences at their original endpoints. Given a desired odd set $R$
in $W$ with $|R|$ congruent modulo two to the selected degree at $w$, use a connected spanning
selection in the subgraph with odd set $R\sd I$. This keeps all selected exterior edges and
gives the prescribed degrees modulo two. In particular successive contractions to a singleton
certify collapsibility. Conversely, identifying vertices in a collapsible graph preserves
collapsibility, since one can prescribe one preimage of each desired odd vertex and project the
resulting selection.

Contract nontrivial collapsible subgraphs until the quotient $Q$ is reduced. Each vertex of $Q$
has a collapsible preimage, called a \emph{block} in this reduction. Indeed, when several blocks
merge, sum a parity prescription within each old block modulo two, realize it on the contracting
subgraph and expand the old blocks as above. The same terminology for blocks will be used for
arbitrary identifications, without a collapsibility assumption. If the blocks of a quotient of
$M$ are $C_1,\ldots,C_k$, then
\begin{equation}\label{eq:blocks}
                  f(M)=f(Q)+\sum_{i=1}^k f_M(C_i).
\end{equation}
This follows by counting separately the internal and surviving edges. Also $F(Q)\le F(M)$. After
augmentation of $M$ project two disjoint spanning trees. Each image contains a spanning tree,
and the two images are edge-disjoint since surviving edges keep their identities.

Every cut of $Q$ lifts unchanged. In particular \eqref{eq:A1} passes to quotients. If a
nonsingleton reduction of a graph satisfying \eqref{eq:A1} is simple, it has at least four
vertices, so every cubic block is a singleton in the original graph. Indeed its opposite shore
contains at least three blocks. A cover of this reduction therefore expands to a cover with the
same number of omissions. Both the degrees and the mutual nonadjacencies of omitted vertices are
preserved.

\subsection{Small values and squares}

We recall the following standard facts from \cite[Theorem E]{CCL}, including the shortfall-two
theorem of \cite{CHL}. A connected reduced graph $M$ is simple and triangle-free, has
$F(M)=f(M)$, and if $F(M)\le2$ then
\begin{equation}\label{eq:list}
                   M\in\{K_1,K_2\}\cup\{K_{2,t}:t\ge1\}.
\end{equation}
In fact a parallel pair and a triangle are both collapsible. Every subgraph of a reduced graph
is reduced. For an induced graph with components on $X_1,\ldots,X_c$ we have
\begin{equation}\label{eq:component}
               f(X)=\sum_{i=1}^c f(X_i)+2(c-1).
\end{equation}
Thus a reduced graph has $f(X)\ge1$ for $|X|\ge2$ and $f(X)\ge2$ for $|X|\ge3$. At order at
least four, disconnected sets have value at least four, and each connected exception to
\eqref{eq:B1} in \eqref{eq:list} contains a square. Hence every square-free reduced graph
satisfies \eqref{eq:B1}.

\begin{lemma}\label{lem:square}
A connected reduced graph of minimum degree at least three with $f(H)=3$ contains no square.
\end{lemma}

\begin{proof}
We give the square argument with the hypotheses needed here. It uses Catlin's $\pi$-reduction as
in \cite[Lemma 2.1 and the proof of Theorem 3.1]{CCL}. Write $x_1,x_2$ and $y_1,y_2$ for the
opposite pairs of a square. Delete its four edges, identify each pair to $x$ and $y$,
respectively, and add $g=xy$. The graph $M$ so obtained is connected with minimum degree at
least three. There were no diagonals. The net losses of two vertices and three edges give
$f(M)=2$.

In a reduction $Q$ of $M$, no block can contain both $x,y$. To see this, suppose such a block
exists and prescribe any even odd set on its split preimage in $H$. Realize the prescription
with the two pair sums at $x,y$ in the collapsible block. Split the pairs, discarding $g$ if
used, and retain every vertex. All components meet the square. A corner is a mismatch if its
current parity differs from its target.

If $g$ was selected, each pair has one mismatch. The length-three square path between the
mismatches connects the four corners and corrects parity. Otherwise each pair has zero or two
mismatches. Some $x_i$ and $y_j$ are already joined by a path, obtained by lifting a simple
$x,y$ path. With zero mismatches add the full square. With just the $x$-pair mismatched add the
path between them via the $y$-corner other than $y_j$, and interchange the roles for the other
pair. With four mismatches use the perfect matching of the square avoiding $x_i y_j$. In each
case the result is connected and spanning with the required parities. This contradicts
reducedness of $H$.

Each block avoiding both special vertices is a singleton by reducedness. For any nontrivial
block $C$ containing just one special vertex, splitting this vertex gives a set $C^*$ of order
at least three with
\[
                       f_H(C^*)=f_M(C)+2 .
\]
Thus $f_M(C)\ge0$. By \eqref{eq:blocks}, $f(Q)\le2$. Only the two special blocks can have degree
below three in $Q$, whereas every $K_{2,t}$ has at least three such vertices. The blocks at
$x,y$ are distinct, so \eqref{eq:list} gives $Q=K_2$ and its only edge comes from $g$. Both
blocks are nontrivial by the minimum degree of $M$. Their values sum to one, so one has value
zero. Its split set induces a reduced graph of value two and order at least three, necessarily
connected by \eqref{eq:component} and hence a $K_{2,t}$. At least one of its vertices of degree
below three is outside the split pair. It has no exterior edge in $H$, a contradiction.
\end{proof}

\subsection{Parity prescriptions on the exceptional graph}\label{sec:petersen}

Use $a_i=i$ and $b_i=i+5$ for $0\le i<5$, with edges
$a_i a_{i+1},b_i b_{i+2},a_i b_i$ and indices modulo five. For later checks the edge list is
\begin{equation}\label{eq:pet}
  01,\ 04,\ 05,\ 12,\ 16,\ 23,\ 27,\ 34,\ 38,\ 49,\ 57,\ 58,\ 68,\ 69,\ 79 .
\end{equation}
This is the disjointness graph on the two-element subsets of a five-element set. The pairs
corresponding to vertices $0,\ldots,9$ in order are
\[
        01,\ 23,\ 04,\ 12,\ 34,\ 24,\ 14,\ 13,\ 03,\ 02.
\]
Thus the graph has diameter two and its automorphisms are transitive on vertices, on edges and
on unordered nonadjacent pairs. It has girth five, since three disjoint pairs require six
symbols and two distinct pairs have at most one common neighbor. Any two distinct vertices can
be separated by two vertex-disjoint pentagons spanning $\Pet$. The two layers separate $0,5$ and
$0,6$, representatives of the two types of pairs.

\begin{lemma}\label{lem:P}
The graph $\Pet$ is reduced, satisfies \eqref{eq:A1}, and has $F(\Pet)=3$. Every nonempty even
subset of $V(\Pet)$ occurs as the odd set of a connected spanning subgraph. For the empty target
there is no spanning solution, but any one vertex can be the sole omission.
\end{lemma}

\begin{proof}
A smaller cut shore has at most five vertices. For orders two through four it induces a forest
and has boundary at least its order plus two. At order five there are at most five induced
edges, giving boundary at least five.

A spanning connected even subgraph would be a Hamilton cycle by cubicity. Such a cycle would use
two or four of the edges $a_i b_i$. Two require the same pair of indices to be consecutive in
both pentagons. With four, suppose $a_0b_0$ is unused. At $a_0,b_0$ both layer edges are forced,
and in each layer the two vertices still lacking a layer edge must be joined. This produces the
proper cycle $a_0a_1b_1b_4a_4a_0$. On the other hand
\[
                  a_1a_2a_3a_4b_4b_2b_0b_3b_1a_1
\]
misses just $a_0$. Transitivity gives every single omission. If a nontrivial collapsible
subgraph contained a vertex $v$, it would also meet the nine-cycle missing $v$. Projecting that
cycle through the subgraph and expanding evenly gives a connected spanning even subgraph, a
contradiction. Thus $\Pet$ is reduced and $F(\Pet)=20-2-15=3$.

Let $\varnothing\ne O\subseteq V(\Pet)$ be even. Suppose first that $O$ contains the ends of an
edge, say $05$. Put $D=V(\Pet)\setminus O$. It suffices to find a forest $A$ in $\Pet-\{0,5\}$
whose components, including isolates, meet $D$ evenly and whose edge complement in $\Pet$ is
connected. Delete from $\Pet$ the subset of $A$ with odd set $D$. All original degrees are odd,
so this gives the desired selection.

For clarity, the following three forests are given by their edge sets. The last column gives the
components on the eight vertices, each written as a string of vertices.
\[
\begin{array}{c|l|l}
 & E(A) & \text{components}\\ \hline
 1 & 23,\ 27,\ 34,\ 49,\ 68,\ 69 & 1,\ 2346789\\
 2 & 12,\ 16,\ 23,\ 34,\ 68,\ 79 & 79,\ 123468\\
 3 & 12,\ 16,\ 23,\ 38,\ 49,\ 79 & 479,\ 12368
\end{array}
\]
In each row the nine complementary edges in \eqref{eq:pet} form a tree. The stabilizer of the
edge $05$ acts transitively on $B=\{1,4,7,8\}$ and on $C=\{2,3,6,9\}$ separately. Indeed the
remaining graph is the cycle $1,2,7,9,4,3,8,6,1$ with chords $23,69$, and rotation by two
positions extends by interchanging $0,5$. If $B$ meets $O$, take row 1 with a member of $O$ in
place of $1$. Otherwise $B\subseteq D$. If $C$ meets $D$, take row 2 with a member of $D\cap C$
in place of $9$. If $D=B$, row 3 works.

If $O$ is independent, its corresponding pairs are pairwise intersecting. Unless all have a
common symbol, there are at most three pairs. Indeed two pairs $ij,ik$ force $jk$ if $i$ is not
common, and no fourth distinct pair meets all three. Up to permutation the nonempty even
possibilities are a nonadjacent pair and the four pairs through a symbol. Connected spanning
witnesses in the labeling \eqref{eq:pet} are
\[
\begin{array}{c|l}
 O & \text{selected edges}\\ \hline
 \{0,2\}&04,\ 12,\ 16,\ 23,\ 27,\ 38,\ 49,\ 57,\ 58,\ 69\\
 \{0,2,8,9\}&05,\ 12,\ 16,\ 23,\ 27,\ 34,\ 49,\ 57,\ 68 .
\end{array}
\]
The parities and connectivity follow directly from the lists.
\end{proof}

\section{Choosing three vertices outside a tree}\label{sec:triples}

Throughout this section $H$ satisfies the hypotheses of Theorem~\ref{th:parity}. Let $n=|V(H)|$,
let $U$ be the set of cubic vertices, and call the other vertices \emph{high}. Write
\[
 s_X=|X\cap U|,\quad \ex_X=\sum_{v\in X\setminus U}(\deg_H(v)-4),
 \quad s=|U|,\quad \ex=\ex_{V(H)} .
\]
For nonempty complementary shores $X,W$ let $\partial X$ denote the cut between them. Counting
degrees and using $|E(H)|=2n-5$ gives
\begin{align}
 s&=10+\ex, \label{eq:cubic}\\
 |\partial X|&= f(X)+f(W)-1=s_W-\ex_W+2(f(X)-3),\label{eq:cuts}\\
 f(W)&=s_W-\ex_W+f(X)-5 .\label{eq:shore}
\end{align}
Here $N(v)$ denotes the open neighborhood and $N[v]=N(v)\cup\{v\}$. A shore of order two has
boundary at least four, and one of order three has boundary at least five. If both shores have
order at least four, \eqref{eq:cuts} and \eqref{eq:B1} give boundary at least five. Thus
\eqref{eq:A1} holds, and cuts with both shores of order at least three have size at least five.
The three-edge cuts are exactly the $s$ cubic singleton cuts.

Call $X$ \emph{tight} if $|X|\ge4$ and $f(X)=3$. For intersecting sets,
\begin{equation}\label{eq:uncross}
 f(X)+f(Y)=f(X\cup Y)+f(X\cap Y)+e(X\setminus Y,Y\setminus X),
\end{equation}
where the last term counts edges between the two indicated sets. Thus if two tight sets meet in
at least four vertices, their union and intersection are tight and no edge joins their
differences. No outside vertex has three neighbors in a tight set, since adding it would violate
\eqref{eq:B1}.

For a triple $S$ write $\core=V(H)\setminus S$ and call this the \emph{core}. We seek a partition
\begin{equation}\label{eq:trees}
 E(H)=E(B)\mathbin{\dot\cup}E(T),\qquad
 B\text{ a spanning tree of }H,\qquad T\text{ a tree on }\core .
\end{equation}
Say that $S$ \emph{admits a partition} if \eqref{eq:trees} holds. Vertices at distance at least
three will be called distant.

\begin{proposition}\label{prop:triples}
The following choices admit a partition.
\begin{enumerate}
\item The vertices of any path of length two.
\item In $H\not\cong\Pet$, the ends $u,v$ of any cubic edge together with some cubic $t$
nonadjacent to both. One further vertex may be forbidden as $t$.
\item Any distant cubic pair $u,v$ together with some cubic $t$ nonadjacent to both.
\end{enumerate}
Here a cubic edge has two cubic ends. In the last two assertions only the pair is fixed in advance.
\end{proposition}

\subsection{A rank obstruction}\label{sec:rank}

Use the two-list case of the matroid partition theorem \cite{EF}. For two graphs on the same set
of edge labels, the labels can be partitioned into a forest of the first graph and a forest of
the second exactly when every label subset $A$ satisfies
\begin{equation}\label{eq:rank}
                         |A|\le r_1(A)+r_2(A).
\end{equation}
Here $r_i$ is the number of vertices minus the number of components on those labels, including
isolates. Loops have rank zero. For completeness, represent the labels by binary incidence
columns, zero for loops. Forests are precisely the independent sets by leaf deletion and the
dependence on every cycle. The rank criterion follows for two vector lists by induction. If
equality holds in \eqref{eq:rank} for a nonempty proper subset of labels, partition it first by
induction. The two parts give bases of its two spans. Quotient both lists by these spans and
subtract the tight equality to get the criterion on the remaining labels. If there is no such
subset, assign one label to a list in which it is nonzero and quotient that list by its vector.
All nonempty remaining subsets had at least one unit of slack and lose at most one rank. The
empty list starts the induction. Necessity follows by summing the ranks.

For \eqref{eq:trees} use $H$ in the first list, and in the second make every edge meeting $S$ a
loop. The second forest is thus supported on $\core$. Since $(n-1)+(n-4)=2n-5$, both forests
must attain the indicated sizes. If \eqref{eq:rank} fails, it fails on some connected component
of the tested edges in the first list. A component disjoint from $S$ satisfies the inequality by
$e(Y)\le 2|Y|-2$, which follows from \eqref{eq:B1} and the small-set counts. In a violating
component let $K$ be its vertices in $S$, $k=|K|>0$, $a_0=e(K)$ and $a$ the number of tested
edges within $K$. Removing $K$ leaves connected pieces on sets $Y_i$, including isolates. Let
$b_i$ count tested edges from $K$ to $Y_i$. The rank sum is $k-1+\sum_i(2|Y_i|-1)$ and the
tested count is at most $a+\sum_i(e(Y_i)+b_i)$. Thus failure requires
\begin{equation}\label{eq:obstruction}
              a+\sum_i p_i>k-1,\qquad p_i=b_i-f(Y_i)-1.
\end{equation}

For $|Y_i|\le3$ the induced graph is a tree, so $p_i=b_i-|Y_i|$. Each member of $K$ has at most
one neighbor in such a piece by girth. Two adjacent members of $K$ cannot both send an edge to a
piece of order at most two. For $|Y_i|\ge4$, \eqref{eq:B1} on $Y_i$ and $K\cup Y_i$ gives
\begin{equation}\label{eq:large}
 p_i\le b_i-4,\qquad
 3\le f(K\cup Y_i)\le 2k-1-a_0-p_i.
\end{equation}
If $k=1$ all terms are nonpositive. If $k=2$ a positive term requires a singleton common
neighbor, unique and possible only for a nonadjacent pair. Neither case gives
\eqref{eq:obstruction}. Thus $K=S$, and the positive terms must sum to at least $3-e(S)$.

If $S$ induces a path, no outside vertex sees two members, by girth. Hence small pieces have
$b_i\le |Y_i|$ and large ones have $p_i\le0$ by \eqref{eq:large}. This proves part 1. In parts 2
and 3 there are $9-2e(S)$ incidences available, and a positive large piece uses at least five.
There is at most one such piece and it contributes at most $2-e(S)$.

\subsection{Extending a cubic edge}\label{sec:edge}

Fix $uv$ as in part 2 and put $R=(N(u)\cup N(v))\setminus\{u,v\}$. This is a set of four
vertices in two neighbor pairs. Reserve the forbidden vertex if it is cubic and outside
$\{u,v\}\cup R$. Let $b\in\{0,1\}$ be the number reserved. Try each of the other cubics outside
$\{u,v\}\cup R$ as $t$, at least $4+\ex-b$ choices. Assume all fail and choose one violating
component for each trial.

Every positive small piece is a singleton common neighbor of $t$ and one base vertex. Indeed a
two-vertex piece would have to see both adjacent base vertices. Since two positive units are
needed and a large piece contributes at most one, each trial vertex meets $R$. It meets at most
one vertex of each neighbor pair by girth. If it meets only $r\in R$, the singleton $r$ and a
large piece $Y$ with contribution one use all seven available incidences. Thus $X_t=S\cup Y$ is
tight by \eqref{eq:large}, contains $R\setminus\{r\}$ and excludes $r$.

Any two sets so obtained meet in $u,v$ and at least two members of $R$. Two trials with the same
unique neighbor $r$ would give a tight union excluding $r$ with three neighbors of $r$ inside. A
trial $t'$ with a different unique neighbor $r'$ must lie in $X_t$, since otherwise $t'r'$ joins
the two differences in \eqref{eq:uncross}.

Fix such an $X_t$ and put $W=V(H)\setminus X_t$. Let $\eta$ indicate that $r$ is cubic and $b'$
count reserves in $W$. Every cubic in $W$ except $r$ and the reserves is a trial vertex with two
neighbors in $R$, at least one in $X_t$. Let $g$ count those with both inside. Counting also the
two edges from $r$ to $S$, \eqref{eq:cuts} gives
\[
              s_W-\ex_W\ge 2+s_W-\eta-b'+g .
\]
Since $\eta,b'\le1$, we must have $\eta=b'=1$ and $g=\ex_W=0$. Each outside trial vertex uses an
edge to $r$, which has at most one incidence left. Hence $s_W\le3$. Now $W$ contains at least
two vertices, and $X_t$ has at least four, contradicting $|\partial X_t|=s_W-\ex_W\le3$.

All trial vertices therefore see two members of $R$, one in each pair. The four possible pairs
can each occur at most once by square exclusion. Put $c=|R\cap U|$. The trial count
$m=8+\ex-c-b$ is at most four, whence $c\ge4+\ex-b$. Let $Y$ consist of the high vertices
outside $R$ and the reserves. After the four edges to the base, $R$ has at most $12+\ex-c$
remaining incidences. The trials use $2m$ of them and have at most one further edge each.
Consequently, if $Y\ne\varnothing$,
\[
 |\partial Y|\le12+\ex-c-m=4+b,\qquad
 2f(Y)=|\partial Y|+s_Y-\ex_Y-4\le 2b.
\]
Thus $|Y|\le b+1$ and there is at most one high vertex outside $R$. This gives
\[
 n\le 10+\ex+4-c+1\le 11+b\le12.
\]
A high vertex would have at least $1+4+8=13$ distinct vertices within distance two, by girth and
minimum degree. So $H$ is cubic of order ten.

We record why such a graph of girth at least five is Petersen. From either end of $uv$ the ball
of radius two contains all ten vertices. The four vertices outside the base and $R$ consequently
realize the four distinct pairs of neighbors in $R$. This saturates $R$, and their last edges
must join complementary pairs to avoid triangles. These data determine the graph, and $\Pet$ has
the required order, girth and degrees. This contradiction proves part 2.

\subsection{Extending a distant cubic pair}\label{sec:distant}

For part 3, fix distant cubics $u,v$. Now $R=N(u)\cup N(v)$ has six vertices. Try each cubic
outside $\{u,v\}\cup R$ as $t$. There are at least $2+\ex$ choices. Assume all fail. For each
trial choose a violating component as in Section~\ref{sec:rank}. A positive small piece
contributes one and contains a neighbor of $t$ in $R$. For a singleton this follows since $u,v$
have no common neighbor. For a pair all three incidences must occur, and those from the base go
to distinct ends. A three-vertex piece contributes at most zero. Since $t$ can meet at most one
member of each base neighborhood, there are at most two positive small pieces. Three units are
needed. Hence there is one positive large piece $Y$, of contribution $p\in\{1,2\}$, and every
trial vertex meets $R$.

Write $X_t=S\cup Y$. If $p=2$, then $X_t$ is tight and $Y$ receives at least six incidences. At
least one neighbor $r$ of $t$ in $R$ is in a positive small piece. The unused incidences after
accounting for $Y$ include the base edges to $R\setminus X_t$ and the edge $tr$. Hence
\begin{equation}\label{eq:m}
              1\le m=|R\setminus X_t|\le2 .
\end{equation}
If $p=1$, the two positive small pieces and $Y$ require at least $2+2+5=9$ incidences. Equality
forces two singletons $r_1,r_2$ adjacent to $t$ and respectively to $u,v$, and all other
incidences go to $Y$. By $p=1$ and $b_Y=5$ we have $f(Y)=3$. Thus
\begin{equation}\label{eq:one}
              R\setminus X_t=\{r_1,r_2\},\qquad f(X_t)=4 .
\end{equation}

\paragraph{Excluding contribution two.}
Suppose some trial has $p=2$, and fix its $X_t,r,m$ as in \eqref{eq:m}. Put
$W=V(H)\setminus X_t$. A trial vertex with just one neighbor in $R$ has a tight witness
excluding that neighbor. All tight witnesses obtained here meet in $u,v$ and at least two
members of $R$, so \eqref{eq:uncross} applies. In particular a trial vertex in $W$ with just one
neighbor in $R$ must have it outside $X_t$, since otherwise the edge joins the two differences.
This neighbor cannot be $r$, since the tight union would then exclude $r$ and contain its base
neighbor, $t$ and the outside trial vertex. Two outside trials with a unique neighbor cannot use
the same one, by the same union argument.

Let $c=|R\cap W\cap U|$, let $\ell$ count outside trials with a unique neighbor in $R$, and let
$z,h,g$ count outside trials with two neighbors there of which zero, one, two, respectively, lie
in $X_t$. Then
\[
 c\le m,\qquad \ell\le m-1,\qquad z\le m-1,\qquad
 s_W=c+\ell+z+h+g .
\]
For $z$ use square exclusion if $m=2$. Count the $m$ base edges, $tr$ and the indicated edges
from outside trials across the cut. Then count the remaining incidences at $R\cap W$ after its
base edges and $tr$. These counts give
\begin{align*}
 m+1+h+2g&\le s_W-\ex_W,\\
 \ell+2z+h&\le 3m-c-1+\ex_W .
\end{align*}
Consequently
\begin{align*}
 g-z&\le c+\ell-m-1-\ex_W\le 0,\\
 s_W-\ex_W&\le 3m-1+g-z\le5 .
\end{align*}
As $X_t$ is tight, $|\partial X_t|=s_W-\ex_W\ge3$, so $|W|\ge3$. The cut bound for two shores of
order at least three now forces equality at five. This requires $m=c=2$. In particular $r$ is
cubic and has at most one neighbor in $W$. By \eqref{eq:shore} we have $f(W)=3$ and $|W|\ge5$.
Removing $r$ leaves value at most two on at least four vertices, violating \eqref{eq:B1}.

\paragraph{When every contribution is one.}
Fix a trial and use \eqref{eq:one}, writing $W=V(H)\setminus X_t$. No other trial meets both
$r_1,r_2$ by square exclusion. Thus each trial in $W$ sends at least one edge to $R\cap X_t$.
Counting the four edges from $S$ to $r_1,r_2$, we obtain
\[
 4+s_W-|U\cap\{r_1,r_2\}|\le|\partial X_t|=s_W-\ex_W+2 .
\]
Both $r_i$ are cubic, and each outside trial has exactly one neighbor among them. Each $r_i$ has
at most one incidence left. To see that $W$ contains no high vertex, enlarge $X_t$ first by the
$r_i$ and then by every outside trial. Each added vertex has at least two neighbors already
inside, so the resulting set has value at most four. If its complement were nonempty it would
have no cubics, and \eqref{eq:cuts} would bound its cut by two.

It follows that $2\le |W|\le4$ and $f(W)=|W|-1$ by \eqref{eq:shore}. The graph on $W$ is a
forest by girth and has $|W|-1$ edges, hence is a tree. The path between $r_1,r_2$ has length at
least three because $t$ sees both. It is the entire tree. Write it as $r_1,a,b,r_2$. The other
neighbors of $a,b$ in $R$ are respectively $r'_2\in N(v)$ and $r'_1\in N(u)$, distinct from
$r_2,r_1$.

In particular $r'_2$ and $r'_1$ lie in $X_t$. Apply the same path conclusion to trial $a$. Its
two missing neighbors are $r_1,r'_2$, and its outside path starts $r_1,t$ since
$N(r_1)=\{u,t,a\}$. The path continues through the third neighbor $w$ of $t$ to $r'_2$. Trial
$b$ similarly gives $r_2,t,w,r'_1$. Here $w$ is a trial vertex, distinct from $a,b$ since $t$
already shares a neighbor with each and triangles are excluded. Both $r'_1,r'_2$ are cubic by
their roles as missing neighbors. Thus the ten vertices
\[
              u,v,r_1,r'_1,r_2,r'_2,t,a,b,w
\]
use all their incidences internally except the third base edge at each of $u,v$. These lead to
the two unused members of $R$, giving a cut of size two. This proves part 3 and completes
Proposition~\ref{prop:triples}.\hfill$\square$

\section{Restoring connectivity after parity correction}\label{sec:local}

The next lemma uses only a partition \eqref{eq:trees} and the stated incidences at the triple.
Its conclusion requires \emph{all} vertices to be connected. In particular a required-even
vertex cannot simply be left isolated.

\begin{lemma}[Local spanning lemma, computer-assisted]\label{lem:local}
Let $H$ be simple and let $S$ admit a partition \eqref{eq:trees}. Fix an even $O\subseteq V(H)$
and call a vertex required even if it is outside $O$. In each of the following cases there is a
connected spanning selection with odd set $O$.
\begin{enumerate}
\item \rowname{P343}, \rowname{P353}, \rowname{P344}. The triple induces a path $x,y,z$ with the
indicated degrees in order. All edges from the triple to the core have distinct core ends. In
\rowname{P343} and \rowname{P353} both ends are required even. In \rowname{P344} the only
restriction is $x\notin O$.
\item \rowname{E}. The triple consists of three required-even cubic vertices inducing exactly
one edge.
\item \rowname{I}. The triple is independent and cubic, and $O\cap S\ne\varnothing$.
\end{enumerate}
There is no further restriction on the target. For the path cases and \rowname{E} we allow a
change of partition for the same $S$.
\end{lemma}

\subsection{The incidence forest and the label tree}

Select all of $T$, and correct parity by adding the unique subset of $B$ with odd set
$O\sd\Odd(T)$, viewing $T$ as having degree zero on $S$. We will specify the partition before
making this correction. Call all three vertices of $S$ \emph{centers}, except in \rowname{I},
where only the required-even vertices of $S$ are centers. In that case every other member of $S$
is odd and has only core neighbors, so it remains attached to the core after any
parity-preserving change.

With no centers the correction suffices. With one center $x$ in \rowname{I}, suppose the
correction misses $x$. Label each core vertex by the unique neighbor of $x$ in its component of
$B-x$. Each of the three neighbors labels itself. From every other core vertex point along $T$
towards its label. There are fewer pointers than tree edges, so some edge $pq$ has no pointer
along it from either end. Its endpoint labels lie on their own sides of $T-pq$. Toggle $pq$ and
the path between its ends in $B$. The two formerly unused edges from $x$ to those labels now
join the two sides. This gives the desired selection.

For the other cases let $F_0$ be $B$ with the centers deleted, and call its components
\emph{labels}. A \emph{spoke} is an edge from a center to the core. Give each spoke a terminal
index at its core end. Different indices may occupy the same position in $T$. Give each terminal
the label of its position. Every component of $F_0$ has a terminal, since $B$ is connected and
all noncenter members of $S$ in \rowname{I} are independent of the centers.

Contracting the components of $F_0$ in $B$ gives a tree $D^*$ on labels and centers. Form a
forest $D$ with the same edge indices by giving each spoke a separate terminal leaf in place of
its label. Thus $D^*$ identifies equally labeled leaves of $D$. We use $D^*$ to compute the
effect of a parity change, and $D$ to certify connections that use only edges at centers. A
label component need not itself be connected by the selected edges.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c|ccccc}
Case & Centers & Labels & Internal edges & Priorities & Required even\\ \hline
\rowname{P343} & \texttt{001122} & \texttt{012345} & $01,12$ & \texttt{042315} & $0,2$\\
\rowname{P353} & \texttt{0011122}& \texttt{0123456}& $01,12$ & \texttt{1403625}& $0,2$\\
\rowname{P344} & \texttt{0011222}& \texttt{0123456}& $01,12$ & \texttt{1403256}& $0$\\
\rowname{E}    & \texttt{0011222}& \texttt{0123345}& $01$    & \texttt{120534} & $0,1,2$\\
\rowname{I}    & \texttt{000111} & \texttt{012234} & none    & none            & $0,1$
\end{tabular}
\caption{Incidences at the centers. The first two strings give the center and the label at each
terminal index. The priority string is indexed by label, with smaller entries earlier. Indices
start at zero.}\label{tab:cases}
\end{table}

Table~\ref{tab:cases} lists all possibilities up to naming the centers and terminals. Edge
indices are those of the spokes followed by the internal edges in the indicated order. For a
path, any repeated label would create a cycle in $B$. In \rowname{E}, contract the edge between
the adjacent centers. The two remaining stars have exactly one common label, since their union
in the quotient is a tree. Name the endpoint with that label center $1$. For the two centers in
\rowname{I} there is again just one shared label. This accounts also for spokes with coincident
core ends.

\subsection{An extremal choice of the partition}\label{sec:priority}

For the first four rows fix the label classes \emph{on the terminals} from one partition. Among
all partitions \eqref{eq:trees} retaining these classes, minimize lexicographically the
component sizes of $F_0$ in the priority order of Table~\ref{tab:cases}. The repeated label of
\rowname{E} has last priority. In these four cases $F_0$ is entirely on the core.

Consider an edge $pq$ of $T$ with different labels $i,j$ at $p,q$, where $i$ has earlier
priority. Then the unique terminal of $i$ lies on the $p$-side of $T-pq$. Otherwise the path in
$F_0$ from $p$ to this terminal contains an edge $ab$ crossing the cut. Exchange $ab$ and $pq$
between the trees. The new core tree is connected across the cut. In $F_0-ab$ the piece of $p$
has lost its only terminal, so adding $pq$ transfers just this piece to the component of $j$.
Reinstating the spokes and center edges gives a spanning tree since $D^*$ has not changed. The
size of $i$ has decreased with no change in any earlier size, a contradiction.

This is the only use of extremality. We now make the parity correction for this partition. In
\rowname{I} a path in $F_0$ may pass through a vertex off $T$, so we impose no direction
constraint there.

\subsection{Compression and switches}\label{sec:switch}

Let $b\subseteq E(D)$ be the corrected selection on edges at centers. Write $D[b]$ for the graph
on the full vertex set of $D$ with these selected edges. If every center reaches a terminal in
$D[b]$, the correction already succeeds.

Add a new pendant leaf at each terminal position for each index there, copying the label at that
position. Take the minimal subtree containing all new leaves. Split vertices of degree greater
than three into trees with trivalent branching vertices, copying their label throughout.
Suppress all degree-two vertices, retaining the label sequence along each suppressed path. The
result is a tree with $h$ named leaves and all internal degrees three, where $h$ is the number
of terminal indices. Its edges will be called \emph{arcs}. Every added edge has equal labels at
its ends. Along an arc every change of label therefore occurs at an original edge of $T$, and
all these original edges separate the same two sets of terminal indices. This remains true if
some positions coincide.

Root the compressed tree at an internal vertex. Write $A_e$ for the terminal indices on the
child side of arc $e$. Read its sequence from child to parent. In an ordered row, process the
labels in priority order, placing the next label in the lowest free position if its terminal
belongs to $A_e$ and the highest free position otherwise. The last label fills the only
remaining position, so a repeated label requires no choice of side. A change $i\to j$ goes
strictly forward in this order. Indeed the earlier-priority label of the two has its terminal on
its own side by Section~\ref{sec:priority}. If it is $i$, it was placed below $j$, and if it is
$j$, it was placed above $i$. For \rowname{I} consecutive labels can change in either direction.

A \emph{switch} at an edge of $T$ toggles that edge and its unique path in $B$. It preserves all
parities. If its endpoint labels are $i,j$, the effect on $b$ is to toggle the indices $P_{ij}$
of the $i,j$ path in $D^*$. A tree path meets each contracted subtree in a connected set,
proving this description. Several switches can be made by symmetric difference. Their
intermediate selections need not be connected.

\begin{lemma}[Terminal cut test]\label{lem:cuttest}
Choose changes on $k$ distinct arcs. Write their shores as $A_1,\ldots,A_k$ and the
corresponding label pairs as $i_tj_t$. Put
\[
                        b'=b\sd\bigtriangleup_{t=1}^k P_{i_tj_t}.
\]
The switches give a connected spanning selection if both conditions below hold.
\begin{enumerate}
\item Every center reaches a terminal in $D[b']$.
\item For each nonempty $J\subseteq\{1,\ldots,k\}$, some component of $D[b']$ has terminal
indices both in $\bigtriangleup_{t\in J} A_t$ and outside it.
\end{enumerate}
\end{lemma}

\begin{proof}
Delete the $k$ chosen original edges of $T$. Contract the remaining $k+1$ trees in the original
$T$ to obtain a tree with $k$ edges. Each nonconstant binary coloring of its vertices, up to
reversal, is specified by the nonempty set $J$ of edges across which the color changes. On
terminal positions one color class, up to reversal, is exactly the symmetric difference in
condition 2. Indeed the indicator of each shore changes across just its own edge.

If the remaining trees were disconnected after adding the selected edges at centers, coloring
one connected component against the others would violate condition 2. This also handles a tree
piece with no terminal and several terminal indices at the same vertex. Condition 1 attaches
every center. Any ignored odd vertex in \rowname{I} has a core neighbor along a selected edge.
Further selected edges can only add connections.
\end{proof}

For example, consider row \rowname{E} with $b=\varnothing$. Suppose an arc with child shore
$\{0\}$ has a change from label $0$ to label $4$. In $D^*$ the path runs from label $0$ through
centers $0,1$, label $3$ and center $2$ to label $4$. Its edge indices are $0,7,3,4,5$. In $D$
these edges give two paths, one joining terminals $0,3$ and the other joining terminals $4,5$.
They contain all three centers, and the first path crosses the indicated shore. Thus one switch
suffices even though the two terminals labeled $3$ need not be connected by selected edges of
$F_0$.

The finite assertion proved next is that whenever $b$ fails the initial attachment test, one,
two or three changes satisfying Lemma~\ref{lem:cuttest} exist among the changes on the
compressed tree. This will finish Lemma~\ref{lem:local}.

\section{Finite verification of the switch bound}\label{sec:verify}

\begin{proposition}[Computer-assisted]\label{prop:finite}
Fix a row of Table~\ref{tab:cases} and a subset $b$ of the edges of $D$ giving even degree at
every required-even center. Take any trivalent tree on the named terminal leaves. Label its
vertices consistently with the leaves and give each arc a walk in labels between its endpoint
labels, directed forward at every change in the ordered rows. If a center fails to reach a
terminal in $D[b]$, there exists a set of at most three changes on distinct arcs that passes the
terminal cut test.
\end{proposition}

The walks can have length zero, and in \rowname{I} their lengths are unbounded. We exclude a
failing family of transitions by a finite search. In particular, the calculation need not bound
the number of vertices that carry any given label.

\subsection{The finite objects}

Starting with the edge between leaves $0,1$, insert the successive leaves $2,\ldots,h-1$ by
subdividing each possible edge and adjoining the new leaf at the subdivision. Removing the
highest leaf and suppressing its neighbor recovers the predecessor uniquely. This enumerates
$(2h-5)!!$ trees. Root at the first subdivision vertex. Reversing the orientation of an arc
complements its shore, reverses its label order in an ordered row and reverses the walk. Whether
a terminal set is split by a subset sum of shores is unchanged, since the sum changes at most by
complementation. Thus a single rooting suffices. For each tree, enumerate all masks $b$ as in
Proposition~\ref{prop:finite} and discard those already attaching all centers.

A mask represents a subset by its binary indicator vector. A candidate consists of an arc and an
unordered pair of distinct labels. On an ordered arc the direction is uniquely determined by the
order of Section~\ref{sec:switch}. In \rowname{I} either direction is allowed. A counterexample
determines a family $\YY$ of candidates by recording every change that occurs and forgetting
multiplicities. It has the following necessary properties.
\begin{enumerate}
\item Some assignment of endpoint labels, consistent at common vertices and with the terminal
labels, admits walks along the arcs using the candidates of $\YY$ and realizing every member of
$\YY$.
\item No subset of $\YY$ of size one, two or three passes Lemma~\ref{lem:cuttest}. A passing
subset necessarily uses distinct arcs, since two equal shores have empty symmetric difference.
It would therefore be realized by changes at distinct original edges.
\item On a given ordered arc no two different candidates in $\YY$ have overlapping \emph{open}
intervals in the arc order. Consecutive changes may share an endpoint.
\end{enumerate}
Call the subsets prohibited in the last two conditions \emph{forbidden}. For a mask $w$ and
terminal subset $A$, let $G(w,A)$ consist of those label pairs $ij$ for which $D[w\sd P_{ij}]$
attaches all centers to terminals and has a component with terminals on both sides of $A$. For
fixed preceding changes, let $w$ be $b$ with their paths toggled. To determine which label pairs
on the last arc would give a passing set, intersect $G(w,A)$ over the one, three or seven
nonempty subset sums of the shores of \emph{all} proposed arcs, using symmetric difference. This
includes sums omitting the last arc. All tests are made on the same final mask. In the program
$G$ is \texttt{good}, and the masks $P_{ij}$ are obtained by testing which edge deletions
separate $i,j$ in $D^*$.

\subsection{A necessary test for walks}

During the search $\PP$ is a family of required candidates and $\QQ$ the pool still allowed. We
look for $\PP\subseteq\YY\subseteq\QQ$. The following test $\poss(\QQ,\PP)$ propagates sets of
labels towards the root. Start a leaf with its prescribed label. At an internal vertex intersect
the incoming sets sent by its children. To send a set along an ordered arc, do the following in
order.
\begin{enumerate}
\item Discard starts later than the tail of any required change on the arc.
\item Close the remaining set under the directed changes in $\QQ$ on this arc.
\item Discard ends earlier than the head of any required change on the arc.
\end{enumerate}
On an unordered arc use undirected reachability without the two endpoint restrictions. The test
succeeds if the root set is nonempty.

Every genuine realization retains its endpoint labels throughout, by induction from the leaves.
On ordered arcs all required changes are between the actual start and end. The closure operation
includes the actual walk in both kinds of arc. The test may succeed without realizing all
required changes, so only failure is conclusive. For fixed $\PP$ the test is monotone increasing
in $\QQ$.

\subsection{Exhaustion of the families}

Remove forbidden singletons from the initial pool, and start with $\PP=\varnothing$. For
$a\in\QQ\setminus\PP$, let $\inc(\QQ,\PP,a)$ remove from $\QQ$ every candidate forming a
forbidden pair with $a$, and every candidate forming a forbidden triple with $a$ and some member
of $\PP$. At each recursive entry $\PP$ contains no forbidden subset and the pool excludes each
candidate that would complete one with required members. The procedure below uses a local copy
of the pool in each call.

\begin{quote}\small
\begin{verbatim}
Check(Q,P):
    if Possible(Q,P) fails: return
    prune by tentative inclusions and return if Possible(Q,P) fails
    if Possible(P,P) succeeds: stop with an unresolved state
    R = P
    for each arc:
        try adjoining to R all remaining candidates of Q on this arc
        if Possible(R,P) would fail: keep this addition
        else: try them individually, keeping each if failure persists
    check that Possible(R,P) fails
    for each a in Q minus R in a fixed order:
        Check(Include(Q,P,a), P union {a})
        delete a from Q
\end{verbatim}
\end{quote}

Pruning by tentative inclusions deletes $a$ if
$\poss(\inc(\QQ,\PP,a),\PP\cup\{a\})$ fails. Indeed any genuine family containing $a$ would
survive the exclusions and pass that test. The program performs this step at depths zero, one
and positive multiples of four, iterating to stability at the root.

For correctness, suppose a genuine $\YY$ survives at a call. It cannot be contained in $\RR$,
since $\poss(\RR,\PP)$ fails and the test is monotone. Consider its first member $a$ in the loop
over $\QQ\setminus\RR$. The deletions after earlier branches have removed no member of $\YY$.
Neither can the exclusions in $\inc$ remove one. Thus $\YY$ survives in the child requiring $a$.
Each child strictly increases the required family. Since there are at most $11\binom{7}{2}=231$
candidates, the recursion terminates, and a genuine failure must lead to an unresolved state.
Such an exit is never accepted as a proof.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{c|rrrrrr}
Case & Trees & Masks & Tests & Calls & Probes & Depth\\ \hline
\rowname{P343} & 105 & 29 & 3,045  & 15,277    & 700,251    & 4\\
\rowname{P353} & 945 & 57 & 53,865 & 542,910   & 32,144,502 & 8\\
\rowname{P344} & 945 & 84 & 79,380 & 2,059,382 & 52,407,931 & 16\\
\rowname{E}    & 945 & 17 & 16,065 & 45,955    & 2,673,681  & 8\\
\rowname{I}    & 105 &  7 & 735    & 735       & 31,122     & 0
\end{tabular}
\caption{Exhaustion of the five cases. Masks are counted after immediate successes are removed.
Tests are tree--mask pairs, calls include the root of each test, probes are tentative inclusions
and depth is the maximum size of the required family.}\label{tab:run}
\end{table}

\paragraph{Implementation and results.}
The verification itself consists entirely of
deterministic integer computations. The program in Appendix~\ref{app:source} gives
Table~\ref{tab:run}. All $153{,}090$ tests close without an unresolved state. Sets of indices
are represented by sums of the bits $2^i$, with exclusive or for symmetric difference. At most
seven terminals, ten vertices of $D$, nine edges of $D$, eleven arcs and twenty-one label pairs
occur. Each individual mask thus fits in an unsigned 32-bit integer. The 64-bit counts of calls
and probes serve only for reporting. This proves Proposition~\ref{prop:finite}. The compression
of Section~\ref{sec:switch} supplies a valid instance of the proposition, and every indicated
change occurs on a genuine edge. Lemma~\ref{lem:cuttest} therefore completes the proof of
Lemma~\ref{lem:local}.

\paragraph{Independent check.}
A second implementation roots at leaf $0$ and recursively divides the other leaves into two
unordered nonempty parts at each branching vertex. It obtains path masks from their odd
endpoints in $D^*$ and enumerates binary colorings of $D$ constant on selected edges. A nonzero
such coloring vanishing on all terminals detects a detached component. The terminal restrictions
of the colorings give exactly the cuts crossed by no selected component. In the walk test this
implementation forces the required steps in order on ordered arcs. On an unordered arc it checks
that the endpoints of mandatory changes belong to one component reachable from an allowed start.
It gives the same tree, mask and test counts, with respectively $14{,}723$, $748{,}981$,
$2{,}637{,}674$, $60{,}380$ and $735$ recursive calls. This check is redundant for
Proposition~\ref{prop:finite}.

\section{Finding a configuration for each target}\label{sec:global}

We return to the hypotheses of Theorem~\ref{th:parity} and the notation of
Section~\ref{sec:triples}. The independent case of Lemma~\ref{lem:local} is available whenever
an odd cubic vertex has a distant cubic partner. We first bound the number of exceptions.

\begin{lemma}\label{lem:J}
Let $J=\{u\in U:\dist(u,w)\le2\text{ for all }w\in U\}$. If $H\not\cong\Pet$, then $|J|\le1$.
\end{lemma}

\begin{proof}
For $u\in J$ with $c$ cubic neighbors, \eqref{eq:cubic} gives
\[
 10+\ex=s
 \le 1+c+\sum_{a\in N(u)}(\deg(a)-1)=10+\ex_{N(u)}
 \le10+\ex .
\]
Thus all positive excess is on $N(u)$, and every neighbor of each member of $N(u)$ is cubic.

First suppose $u,w\in J$ are adjacent. All neighbors of both are cubic, so $\ex=0$. Four cubics
lie outside the two vertices and their four external neighbors. To be at distance two from both
$u$ and $w$, each of these four must meet one external neighbor at each end. The pairs are
distinct by girth. This saturates the external neighbors, so at most four edges leave $U$. If
$W=V(H)\setminus U$ is nonempty, its vertices have degree four and $2f(W)=|\partial W|-4\le0$.
The density bounds allow only a singleton. It would have to see all four remaining cubics, two
of which share an external neighbor, making a square. Thus $H$ is cubic of order ten.

Now let distinct $u,w\in J$ have distance two, with common neighbor $v$. Put
$A=N(u)\setminus\{v\}$ and $C=N(w)\setminus\{v\}$. These pairs are disjoint and avoid $N[v]$.
All positive excess is at $v$, the only possible common neighbor. All neighbors of $v$ are
cubic. Whether $v$ is cubic or high, $N[v]$ contains $4+\ex$ cubics, leaving six outside it.

Let $a=|A\cap U|$, $c=|C\cap U|$. Each of the $6-a-c$ other cubics outside $N[v]$ must see one
member of each pair. The resulting members of $A\times C$ are distinct by girth. Also each cubic
member of either pair must see a member of the other to be within distance two of the opposite
base vertex. Thus at least $\max(a,c)$ pairs are edges, disjoint from the previous pairs by
triangle exclusion. We obtain
\[
                       6-a-c+\max(a,c)\le4.
\]
It follows that $a=c=2$. There are exactly two direct edges, forming a matching, and the two
remaining cubics realize the two other pairs. This saturates $A\cup C$. The eight vertices
$(U\setminus N[v])\cup\{u,w\}$ have boundary at most four, with two edges going to $v$ and at
most one more at each remaining cubic. The opposite shore has order at least two by
\eqref{eq:cubic} and at most two by the cut bound of Section~\ref{sec:triples}. Again $H$ is
cubic of order ten. In both cases the last paragraph of Section~\ref{sec:edge} identifies $H$ as
$\Pet$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:parity}]
Assume $H\not\cong\Pet$. Fix any even target $O$. If a member of $O\cap U$ has a distant cubic
partner, extend the pair by Proposition~\ref{prop:triples}(3), proved in
Section~\ref{sec:distant}, and apply \rowname{I} of Lemma~\ref{lem:local}. Otherwise
$O\cap U\subseteq J$, so at most one cubic vertex is prescribed odd.

If there is a cubic edge, there is one with both ends required even. Indeed, if an edge meets an
odd cubic $u$, then $u\in J$, and the equality in the proof of Lemma~\ref{lem:J} shows that all
neighbors of the opposite end are cubic. Either of its other edges works. Extend the
required-even edge by Proposition~\ref{prop:triples}(2), forbidding the possible odd cubic. This
gives case \rowname{E}.

Suppose finally that $U$ is independent. Put $A=U\setminus O$. At least $3|A|\ge27+3\ex$
incidences go from $A$ to high vertices. Suppose none of the path cases applies with the
indicated cubic ends in $A$. Each vertex of degree four or five then has at most one neighbor in
$A$. A degree-four vertex with one such neighbor has no degree-four neighbor, by exclusion of
\rowname{P344}. Let $\ell$ count those degree-four vertices with a neighbor in $A$. Their other
$3\ell$ incidences go to vertices of degree at least five with at most three exceptions at the
possible odd cubic.

Write $j_v=\deg(v)$ and $c_v=|N(v)\cap A|$. Counting the capacity remaining at vertices of
degree at least five yields
\[
 3|A|=\ell+\sum_{j_v\ge5}c_v
 \le 1+\sum_{j_v\ge5}\left(c_v+\frac{j_v-c_v}{3}\right)
 \le 1+3\ex .
\]
For $j_v=5$ use $c_v\le1$, and for $j_v\ge6$ use $j_v\le3(j_v-4)$. This contradicts the lower
bound. We therefore have a path of one of the three types. Its core neighbors are distinct by
girth. Proposition~\ref{prop:triples}(1) supplies the partition and Lemma~\ref{lem:local}
supplies the spanning selection. Since $O$ was arbitrary, $H$ is collapsible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{cor:three}]
For a connected reduced graph of minimum degree at least three, $F=f$. At value three
Lemma~\ref{lem:square} excludes squares. Simplicity, triangle exclusion and \eqref{eq:B1} now
give the hypotheses of Theorem~\ref{th:parity}. Reducedness excludes collapsibility.
Lemma~\ref{lem:P} proves the converse.

For the corollary, reduce the input to $Q$. Shortfall cannot increase and all cuts lift. If $Q$
is a singleton, expansion gives collapsibility. Otherwise $Q$ has minimum degree at least three,
so \eqref{eq:list} and Theorem~\ref{th:main} give $Q\cong\Pet$. Under \eqref{eq:A1} each block
is a singleton because it has boundary three and there are at least nine vertices on the other
shore.
\end{proof}

\subsection{Tight induced subgraphs}

\begin{corollary}\label{cor:tight}
In a square-free reduced graph, the sets $X$ of order at least four with $f(X)=3$ are exactly
those inducing a tree on four vertices, a pentagon or $\Pet$.
\end{corollary}

\begin{proof}
By \eqref{eq:component} and the small-set bounds such a set induces a connected graph. At orders
four and five the edge counts are three and five, respectively, and girth gives the conclusion.
At order at least six deletion of a vertex of internal degree $j$ changes the value by $j-2$.
Thus the minimum degree is at least two by \eqref{eq:B1}. Repeatedly delete vertices of degree
two, preserving the value, reducedness and girth. The process cannot reach order five, since
restoring the last deleted vertex to a pentagon would join two vertices at distance at most two
and produce a triangle or square. Consequently the process ends with a connected reduced graph
of minimum degree at least three and value three. By Theorem~\ref{th:main} it is $\Pet$. Its
diameter is two, so again no vertex could have been deleted. The converse follows by counting
edges.
\end{proof}

\section{The reduced cover formulation}\label{sec:roots}

We give the reduction in both directions to specify the roles of the cut condition and the cubic
omissions. For a graph $R$, its line graph $L(R)$ has vertex set $E(R)$, two vertices adjacent
when the corresponding edges meet. A connected even subgraph of $R$ meeting at least one
endpoint of every edge gives a Hamilton cycle of $L(R)$ when $|E(R)|\ge3$. Indeed take an Euler
tour and insert each unused edge at a visit to one of its endpoints, placing all edges assigned
to the same visit consecutively. If the subgraph consists of a singleton, all edges form a
clique in the line graph. This is the dominating closed trail criterion of Harary and
Nash-Williams \cite{HNW} in the direction we need.

\begin{proposition}\label{prop:equiv}
The Matthews--Sumner conjecture holds if and only if every reduced root has a cover.
\end{proposition}

\begin{proof}
Let $G$ be $4$-connected and claw-free. By Ryj\'a\v cek's closure theorem \cite{closure}, its
closure is a line graph $L(R)$ of a simple triangle-free graph and has the same circumference as
$G$. The closure is a spanning supergraph of $G$, so it is $4$-connected. Discard isolated
vertices of $R$ to make $R$ connected. For each $ab\in E(R)$,
\[
                 \deg_R(a)+\deg_R(b)-2=\deg_{L(R)}(ab)\ge4 .
\]
Thus every edge has an endpoint of degree at least three. In particular every degree-two vertex
has two distinct neighbors of degree at least four.

Form $K$ on the vertices of degree at least three in $R$. Keep their mutual edges as direct
edges, and for each degree-two vertex put a link between its two neighbors. Discard pendant
edges. The multigraph $K$ is connected, and if it has just one vertex all edges of $R$ meet that
vertex.

Consider a cut of $K$ of size at most three. In $R$ delete the edge for each crossing direct
edge and one of the two edges for each crossing link. The remaining edges associated to opposite
shores cannot meet. Indeed every edge still has an original endpoint of degree at least three,
and no surviving two-edge passage through a degree-two vertex crosses the cut. In $L(R)$ at most
three vertices have been deleted, so one shore has lost all edges of $R$ incident with its
members. Two such members would together be incident with at least five edges by simplicity.
Thus the vanished shore is a single vertex of degree three in $R$, and the cut consists of its
three direct edges, since a degree-three vertex cannot be adjacent to a degree-two vertex. In
particular $K$ satisfies \eqref{eq:A1}.

Reduce $K$ by collapsible contractions. A singleton reduction gives a spanning connected even
selection in $K$. Otherwise the reduction is a reduced root, and a cover of it expands to a
cover of $K$. Each omitted vertex is a singleton of degree three in $R$ with only direct
incidences, by the cut argument and the size of the opposite shore. Restore the two-edge paths
for selected links. The resulting connected even subgraph of $R$ meets every edge. Indeed all
links and pendant edges have their ends of degree at least three visited, and the omitted ends
of direct edges are independent. The line graph criterion gives a Hamilton cycle in the closure
and hence in $G$.

Conversely, let $H$ be a reduced root and form $\widehat H$ by adding one leaf at each vertex of
degree at least four. The line graph $L(\widehat H)$ is claw-free since each neighborhood is
covered by two endpoint cliques. It has at least five vertices. Removing at most three edges
from $H$ either leaves it connected or isolates a cubic vertex from a connected remainder.
Indeed the first disconnection must occur at the third deletion, and \eqref{eq:A1} applies. All
surviving pendant edges are attached to the component with edges. Hence $L(\widehat H)$ is
$4$-connected.

Assume the conjecture and take a Hamilton cycle of $L(\widehat H)$. Label each transition by the
common endpoint of the consecutive edges of $\widehat H$. No label is a leaf. Consecutive labels
coincide or are joined by the intervening edge, which is used only once. Suppressing stays gives
a closed trail in $H$, possibly a single vertex. All vertices of degree at least four occur as
labels because of their pendant edges. Each original edge has at least one end among the labels.
The trail therefore gives a cover.
\end{proof}

In particular let $G$ be $4$-connected and claw-free, and let $H$ be the reduction of $K$
constructed in the forward direction. If $F(H)\le3$, then $G$ is Hamiltonian. Indeed $H$ is a
singleton or, by \eqref{eq:list} and Theorem~\ref{th:main}, the Petersen graph, whose nine-cycle
suffices. Theorem~\ref{th:five} gives the same Hamiltonicity conclusion when $H$ is square-free
of shortfall five and has either configuration in that theorem.

\section{Replacing a Petersen subgraph}\label{sec:replace}

Any copy of $\Pet$ in a reduced graph is induced. An extra edge between two nonadjacent vertices
would create a triangle by diameter two. Let $P$ denote the vertex set of a copy. We call edges
with one end in $P$ and one outside it \emph{exterior edges of the copy}. The attachment set
consists of their ends in $P$.

The contraction of subgraphs with prescribed attachments for dominating closed trails was
studied by Broersma et al.\ \cite[Theorems 4 and 5]{contract}. Their weak contractibility
theorem assumes one exterior incidence at each attachment vertex. Here a vertex may have several
such incidences. Our lifts preserve the selected edges outside the copy individually, including
their original endpoints.

\subsection{One contracted vertex}

Suppose the attachment set is proper. Identify $P$ to $w$, deleting its internal edges, to
obtain $H/P$. A cover visiting $w$ lifts with at most one new omission. In fact the vertices of
$P$ receiving odd numbers of selected exterior incidences form an even set $I$. If $I$ is
nonempty, use Lemma~\ref{lem:P} to realize it on all ten vertices. If $I$ is empty, choose a
nine-cycle omitting a vertex outside the attachment set. The restored selection connects all
attachments, corrects the exterior parities and uses the same exterior edges. The possible new
omission has degree three in $H$ and no outside neighbor.

We record the parity version. Given an even target $O\subseteq V(H)$, retain it outside $P$ and
prescribe $w$ odd exactly when $|O\cap P|$ is odd. From a connected spanning realization on the
quotient we may prescribe
\begin{equation}\label{eq:localtarget}
                       (O\cap P)\sd I
\end{equation}
inside the copy. If this set is empty, an omission must avoid $O$ as well as the attachments.
Every vertex outside the attachment set then automatically avoids $O$, since $O\cap P=I$. Thus
any one such vertex may be fixed in advance as the sole possible omission. The same proof works
when $H=P$ with a singleton quotient.

\subsection{Two replacement vertices}

If every vertex is an attachment, the empty internal prescription is a genuine obstruction to a
spanning lift of the preceding kind. We retain an exterior connection between distinct vertices
of $P$.

\begin{lemma}\label{lem:split}
Let $H$ be connected and satisfy \eqref{eq:A1}. Suppose $H[P]\cong\Pet$ and every vertex in $P$
has an exterior edge. There is a partition of $P$ into two classes with the following property.
Delete the fifteen internal edges, identify each class to a vertex $a$ or $b$, and add $g=ab$,
obtaining $M$. Then $M$ satisfies \eqref{eq:A1}, both $a,b$ have degree at least four, and
\[
                             f(M)=f(H)-2 .
\]
Every cover of $M$ lifts to a cover of $H$ visiting all of $P$, with the same omissions and the
same selected edges outside $E(H[P])$ after discarding $g$.
\end{lemma}

\begin{proof}
Let $R$ be $H$ with only the internal edges of $P$ deleted. Each component of $R$ meets $P$. If
it met $P$ just in $i$, its boundary in $H$ would consist of the three Petersen edges at $i$.
The component has another vertex by the attachment hypothesis, and its complement contains nine
other vertices of $P$. This contradicts \eqref{eq:A1}.

In a component with $k$ members of $P$, choose a spanning tree and prescribe as odd any
$2\lfloor k/2\rfloor$ of those members. Realize this set by a subset of tree edges. Pair the
selected incidences at each vertex, leaving one unpaired at each odd vertex. Following the pairs
gives $\lfloor k/2\rfloor$ edge-disjoint paths with distinct endpoints, since the forest has no
circuit. There are at least four paths altogether, as $\lfloor k/2\rfloor\ge k/3$ for $k\ge2$
and the counts $k$ sum to ten.

Put the ends of each path in opposite classes, assigning the remaining vertices of $P$
arbitrarily. Along each path at least one segment between successive visits to $P$ joins
opposite classes. These segments give at least four edge-disjoint $a,b$ paths in $M-g$. Thus
every cut separating $a,b$ has size at least five including $g$. Any other cut lifts to $H$ with
its size unchanged and satisfies \eqref{eq:A1}. In particular the degree requirement holds.
Eight vertices and a net fourteen edges have been lost, giving the value formula.

A cover visits $a,b$. If it uses $g$, delete $g$. Connectivity persists, since a connected even
graph has no bridge by parity across cuts. In particular a simple selected $a,b$ path remains.
Restore all original endpoints of selected edges and retain all vertices of $P$, including any
isolates. Every component meets $P$, and the path joins two distinct vertices $i,j$ of $P$. The
odd set $I$ of exterior incidences in $P$ is even by degree summation. If $I\ne\varnothing$,
realize it by a connected spanning selection in $H[P]$ using Lemma~\ref{lem:P}. Otherwise choose
two disjoint spanning pentagons separating $i,j$, as in Section~\ref{sec:petersen}. The path
joins the pentagons, and all components attach to them. The resulting selection is connected and
even, and the old omissions retain their degrees and mutual nonadjacencies in $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:minimal}]
Let $H$ be a minimum-order reduced root without a cover and suppose it contains $\Pet$. By
Lemma~\ref{lem:P} the copy is proper. With a proper attachment set use the one-vertex
contraction. If its complement has just one vertex, the quotient has at least three parallel
edges, and selecting two visits both vertices. Otherwise the contracted vertex has degree at
least four by \eqref{eq:A1}. With all vertices attached, use Lemma~\ref{lem:split}.

In each remaining case the smaller graph satisfies \eqref{eq:A1} and the replacement vertices
must be visited in any cover by their degrees. Reduce it. A singleton expands to a spanning
connected even subgraph. A nonsingleton reduction is a smaller reduced root and so has a cover
by minimality. Its cubic blocks are singletons, so the cover expands without new omissions. We
can now apply the corresponding Petersen lift, contradicting the choice of $H$.
\end{proof}

Combining Theorem~\ref{th:minimal} with Proposition~\ref{prop:equiv}, it suffices for
Matthews--Sumner to find covers of reduced roots containing no Petersen subgraph. By
Corollary~\ref{cor:tight}, in such a root every square-free induced subgraph on at least six
vertices has value at least four.

\section{Covers at shortfall five}\label{sec:five}

Here $H$ is a square-free reduced root with $F(H)=f(H)=5$. We first note the effect of an
arbitrary identification. For any $W\subseteq V(H)$ of order at least four, the quotient $H/W$
is collapsible. Indeed reduce $H/W$ to $Q$ and consider the preimages of $V(Q)$ in the original
$H$. The preimage containing $W$ has value at least three by \eqref{eq:B1} and the others have
nonnegative value. Thus $f(Q)\le2$ by \eqref{eq:blocks}. If nonsingleton, $Q$ has minimum degree
at least three by lifting cuts, contrary to \eqref{eq:list}. Expansion of the singleton
certifies collapsibility of $H/W$.

\begin{proof}[Proof of Theorem~\ref{th:five}]
Let $P$ induce a copy of $\Pet$. If some vertex of $P$ has no exterior edge, take a spanning
connected even selection in $H/P$ and apply the one-vertex lift. This gives at most one cubic
omission, which may be confined to any fixed vertex of $P$ without an exterior edge.

Suppose all ten vertices have exterior edges. Use the graph $M$ of Lemma~\ref{lem:split}. It
satisfies \eqref{eq:A1} and has $f(M)=3$. To control its reduction we must check the values of
the blocks in $M$. For $Z\subseteq V(H)\setminus P$ put
\[
        v(Z)=2|Z|-e_H(Z)-e_H(Z,P)=f_H(P\cup Z)-3\ge0
\]
by \eqref{eq:B1}, also for $Z=\varnothing$. A set consisting of $Z$ and exactly one of $a,b$ has
value at least $v(Z)$ in $M$, since it receives at most $e_H(Z,P)$ edges from that vertex. With
both $a,b$ it has value $1+v(Z)$. Nonempty sets avoiding both have nonnegative value by
reducedness of $H$. Thus a reduction $Q$ of $M$ has $f(Q)\le3$ by \eqref{eq:blocks}. A
nonsingleton $Q$ would have minimum degree at least three and would be $\Pet$ by \eqref{eq:list}
and Theorem~\ref{th:main}. Every block would then be a cubic singleton by \eqref{eq:A1},
impossible since $a,b$ are high. Therefore $M$ is collapsible. Lift a spanning connected even
selection using Lemma~\ref{lem:split} to obtain a spanning cover of $H$.

Now suppose the two shores $X,Y$ have order at least four and $|\partial X|\le4$. Counting edges gives
\[
                         f(X)+f(Y)=5+|\partial X|-2\le7 .
\]
Each summand is at least three, so one equals three, say $f(X)=3$. A four-vertex shore induces
at most three edges and has boundary at least $12-6=6$. A five-vertex shore induces at most five
edges and has boundary at least $15-10=5$. Thus $|X|\ge6$ and Corollary~\ref{cor:tight} gives
$H[X]\cong\Pet$. At most four vertices of $X$ are attachments. The first lift gives a cover
visiting all cut endpoints with at most one omission strictly inside $X$.
\end{proof}

In the cut case the possible omission can be fixed independently of the parity prescription.
Choose the Petersen shore $X$ and any vertex $x\in X$ with no exterior edge before the target is
specified. For \emph{every} even $O\subseteq V(H)$ there is a connected selection with odd set
$O$ visiting all vertices other than possibly $x$. Indeed $H/X$ is collapsible and the lift with
target \eqref{eq:localtarget} applies. If $x\in O$ the selection necessarily spans.

The cut hypothesis leaves out, for example, the cut about two adjacent cubic vertices. More
generally, a square-free reduced root of shortfall five without a cover would have no Petersen
subgraph and all cuts with both shores of order at least four would have size at least five. In
particular every set of order at least six would have value at least four. The edge count
explains a remaining difficulty. For $n=|V(H)|$ and $f(H)=5$, removing a spanning tree leaves
$n-6$ edges. If these form a forest on the $n-3$ vertices outside a triple, the forest has three
components. The terminal cut test starts with one core tree. A general method for joining the
three components while retaining an independent set of cubic omissions is still needed.

\appendix
\section{Reproducing the finite verification}\label{app:source}

The following is the complete C++17 source for Proposition~\ref{prop:finite}. Copy the listing
into \texttt{verify\_parity.cpp}. With GCC, run
\begin{verbatim}
g++ -std=c++17 -O3 -Wall -Wextra verify_parity.cpp -o verify_parity
./verify_parity
\end{verbatim}
The program requires no data files. The columns of the output after the case name match
Table~\ref{tab:run} in order. A successful run ends with \texttt{All states certified.} The
counts were also reproduced with \texttt{-D\_GLIBCXX\_ASSERTIONS} and \texttt{-ftrapv}. A failed
check or an unresolved family terminates the program with nonzero status.

The array \texttt{forced} represents $\PP$ and \texttt{pool} represents $\QQ$, indexed by arc
with one bit per label pair. The vector \texttt{picked} lists the required candidates. The
functions \texttt{initialize} and \texttt{impose} implement the forbidden sets,
\texttt{possible} implements the walk test, and \texttt{search} performs the recursion. The
order of an arc is stored in \texttt{pos}. The array \texttt{shore} records the terminal cuts.

\begingroup
\footnotesize
\begin{verbatim}
// Verification of the local spanning lemma. C++17, GCC or Clang.
// One bit per incidence, label, or label pair, as specified by its use.
// An unsuccessful verification always exits with a nonzero status.
#include <algorithm>
#include <array>
#include <cstdint>
#include <cstdlib>
#include <iostream>
#include <string>
#include <utility>
#include <vector>
using namespace std;
using Mask = uint32_t;
using Family = array<Mask,11>;       // transition set on each arc
using Edge = pair<int,int>;

void check(bool ok) {
    if (!ok) { cerr << "verification failed\n"; exit(1); }
}
int low(Mask x) { return __builtin_ctz(x); }  // only invoked for x != 0
Mask bit(int i) { return Mask(1) << i; }

struct Case {
    string name, centers, labels, priority;
    int numberCenters, evenCenters;
};
// centers and labels are indexed by terminal. In E the first two centers
// are adjacent. In P all three form a path. In I neither is adjacent.
const Case cases[] = {
    {"P343","001122","012345", "042315", 3,5},
    {"P353","0011122","0123456","1403625",3,5},
    {"P344","0011222","0123456","1403256",3,1},
    {"E",   "0011222","0123345","120534",3,7},
    {"I",   "000111", "012234", "",      2,3}
};

struct Verification {
    Case spec;
    int n,q,m=0,r,L;                // terminals, labels, pairs, edges of D, arcs
    int terminal[7], anchor[7]={};
    vector<Edge> D;                 // terminals numbered before centers
    Mask pairBits[21], flip[21];
    Mask outgoing[11][128], crosses[128]={};
    int pos[11][7], start[11][21], finish[11][21];
    Mask before[11][21], after[11][21];
    bool admissible[512]={}, attached[512]={};
    Mask good[512][128]={};        // good[b][cut] gives possible last pairs
    Mask base=0, shore[11];
    int child[11], post[14], countPost;
    vector<int> children[14];
    Family incompatible[11][21]{}, initial{}, forced{};
    vector<Edge> picked;
    uint64_t nodes=0, probes=0, tests=0;
    int deepest=0, masks=0, shapes=0;

    // Return the component of a in a small graph with the indicated edges.
    Mask reach(const vector<Edge>& edges, Mask used, int a) const {
        Mask seen=bit(a), old;
        do {
            old=seen;
            for (Mask f=used; f; f&=f-1) {
                auto [i,j]=edges[low(f)];
                if (seen & (bit(i)|bit(j))) seen |= bit(i)|bit(j);
            }
        } while (old!=seen);
        return seen;
    }

    explicit Verification(Case c):spec(c) {
        n=c.labels.size(); q=1+*max_element(c.labels.begin(),c.labels.end())-'0';
        L=2*n-3;
        check(n<=7 && q<=7 && c.centers.size()==size_t(n));
        vector<Edge> quotient;
        for(int i=0;i<n;i++) {
            int v=c.centers[i]-'0';
            terminal[i]=c.labels[i]-'0';
            anchor[terminal[i]]|=bit(i);
            D.emplace_back(i,n+v);
            quotient.emplace_back(terminal[i],q+v);
        }
        int internal=c.name=="I"?0:(c.name=="E"?1:2);
        for(int i=0;i<internal;i++) {
            D.emplace_back(n+i,n+i+1);
            quotient.emplace_back(q+i,q+i+1);
        }
        r=D.size();
        check(r<=9 && r==q+c.numberCenters-1);
        check(reach(quotient,bit(r)-1,0)==bit(r+1)-1);
        if (!c.priority.empty()) {
            string sorted=c.priority;
            sort(sorted.begin(),sorted.end());
            check(sorted==string("0123456").substr(0,q));
            for(int i=0;i<q;i++)
                if (__builtin_popcount(anchor[i])>1) check(c.priority[i]-'0'==q-1);
        }
        for(int i=1;i<q;i++) for(int j=0;j<i;j++) {
            pairBits[m]=bit(i)|bit(j);
            flip[m]=0;
            for(int e=0;e<r;e++)
                if (!(reach(quotient,(bit(r)-1)^bit(e),i)&bit(j))) flip[m]|=bit(e);
            for(Mask a=0;a<bit(q);a++)
                if (__builtin_popcount(a&pairBits[m])==1) crosses[a]|=bit(m);
            m++;
        }
        Mask hit[512][128]={};
        for(Mask b=0;b<bit(r);b++) {
            Mask odd=0;
            for(Mask f=b;f;f&=f-1) {
                auto [u,v]=D[low(f)];
                odd^=bit(u)|bit(v);
            }
            admissible[b]=!((odd>>n)&c.evenCenters);
            attached[b]=true;
            for(int i=0;i<c.numberCenters;i++) {
                Mask part=reach(D,b,n+i)&(bit(n)-1);
                if (!part) attached[b]=false;
                for(Mask x=0;x<bit(n);x++)
                    if ((x&part)&&(~x&part)) hit[b][x]=1;
            }
        }
        for(Mask b=0;b<bit(r);b++) for(int t=0;t<m;t++) {
            Mask w=b^flip[t];
            if(attached[w]) for(Mask x=0;x<bit(n);x++)
                if(hit[w][x]) good[b][x]|=bit(t);
        }
    }

    // Orient the compressed tree towards internal vertex n.
    Mask orient(const vector<Edge>& edges,int x,int parent) {
        Mask set=x<n?bit(x):0;
        children[x].clear();
        for(int e=0;e<L;e++) {
            auto [u,v]=edges[e];
            if (v==x) swap(u,v);
            if (u!=x||v==parent) continue;
            child[e]=v;
            children[x].push_back(e);
            shore[e]=orient(edges,v,x);
            set|=shore[e];
        }
        post[countPost++]=x;
        return set;
    }
    void directions() {
        for(int e=0;e<L;e++) {
            if(spec.priority.empty()) {
                copy(crosses,crosses+bit(q),outgoing[e]);
                continue;
            }
            int lo=0,hi=q-1;
            for(int j=0;j<q;j++) {
                int i=spec.priority.find(char('0'+j));
                pos[e][i]=(anchor[i]&shore[e])?lo++:hi--;
            }
            fill(outgoing[e],outgoing[e]+bit(q),0);
            for(int t=0;t<m;t++) {
                int i=low(pairBits[t]), j=low(pairBits[t]^bit(i));
                if(pos[e][i]>pos[e][j]) swap(i,j);
                int a=pos[e][i], b=pos[e][j];
                start[e][t]=a; finish[e][t]=b;
                before[e][t]=after[e][t]=0;
                for(int h=0;h<q;h++) {
                    if(pos[e][h]<=a) before[e][t]|=bit(h);
                    if(pos[e][h]>=b) after[e][t]|=bit(h);
                }
                for(Mask s=0;s<bit(q);s++)
                    if ((s&bit(i))&&!(s&bit(j))) outgoing[e][s]|=bit(t);
            }
        }
    }
    void initialize() {
        for(int e=0;e<L;e++) {
            Mask a=shore[e];
            initial[e]=(bit(m)-1)&~good[base][a];
            for(int t=0;t<m;t++) {
                auto p=good[base^flip[t]];
                for(int f=0;f<L;f++) {
                    Mask b=shore[f];
                    incompatible[e][t][f]=p[a]&p[b]&p[a^b];
                }
                if(!spec.priority.empty()) for(int u=0;u<m;u++)
                    if(u!=t && finish[e][u]>start[e][t] && start[e][u]<finish[e][t])
                        incompatible[e][t][e]|=bit(u);
            }
        }
    }

    // Necessary condition for the prescribed labels and forced transitions.
    // The test may allow paths missing forced transitions within the bounds.
    bool possible(const Family& pool) const {
        Mask at[14];
        for(int i=0;i<countPost;i++) {
            int x=post[i];
            Mask w=x<n?bit(terminal[x]):bit(q)-1;
            for(int e:children[x]) {
                Mask a=at[child[e]], end=bit(q)-1;
                if(!spec.priority.empty())
                    for(Mask f=forced[e];f;f&=f-1) {
                        a&=before[e][low(f)];
                        end&=after[e][low(f)];
                    }
                while(Mask next=pool[e]&outgoing[e][a]) a|=pairBits[low(next)];
                w&=a&end;
                if(!w) return false;
            }
            at[x]=w;
        }
        return true;
    }

    // A proposed additional pair rules out completions of winning sets of
    // cardinalities two and three. The entry for (e,t) is still in pool.
    void impose(Family& pool,int e,int t) const {
        for(int f=0;f<L;f++) pool[f]&=~incompatible[e][t][f];
        for(auto [g,u]:picked) {
            Mask a=shore[e], b=shore[g];
            auto p=good[base^flip[t]^flip[u]];
            Mask ab=p[a]&p[b]&p[a^b];
            if(!ab) continue;
            for(int f=0;f<L;f++) {
                Mask c=shore[f];
                pool[f]&=~(ab&p[c]&p[a^c]&p[b^c]&p[a^b^c]);
            }
        }
    }

    void search(Family pool) {
        nodes++;
        int d=picked.size();
        deepest=max(deepest,d);
        if(!possible(pool)) return;
        // Optional pruning by tentative inclusions.
        bool again=(d<=1 || d%4==0);
        while(again) {
            again=false;
            for(int e=0;e<L;e++) for(Mask f=pool[e]&~forced[e];f;f&=f-1) {
                int t=low(f);
                Family trial=pool;
                impose(trial,e,t);
                forced[e]|=bit(t);
                probes++;
                if(!possible(trial)) {
                    pool[e]&=~bit(t);
                    again=(d==0);
                }
                forced[e]^=bit(t);
            }
            if(!possible(pool)) return;
        }
        if(possible(forced)) {
            cerr<<"Unresolved state in "<<spec.name<<" base "<<base<<'\n';
            exit(2);
        }
        // Grow an infeasible family. Some transition outside it is required.
        Family fail=forced;
        for(int i=0;i<countPost;i++) for(int e:children[post[i]]) {
            fail[e]=pool[e];
            if(!possible(fail)) continue;
            fail[e]=forced[e];
            for(Mask f=pool[e]&~forced[e];f;f&=f-1) {
                Mask t=bit(low(f));
                fail[e]|=t;
                if(possible(fail)) fail[e]^=t;
            }
        }
        check(!possible(fail));
        for(int e=0;e<L;e++) for(Mask f=pool[e]&~fail[e];f;f&=f-1) {
            int t=low(f);
            Family next=pool;
            impose(next,e,t);
            forced[e]|=bit(t);
            for(int j=0;j<L;j++) check((forced[j]&~next[j])==0);
            picked.emplace_back(e,t);
            search(next);
            picked.pop_back();
            forced[e]^=bit(t);
            pool[e]^=bit(t);
        }
    }
    void enumerate(vector<Edge>& edges,int j) {
        if(j==n) {
            countPost=0;
            check(orient(edges,n,-1)==bit(n)-1 && countPost==2*n-2);
            directions();
            shapes++;
            for(base=0;base<bit(r);base++) if(admissible[base]&&!attached[base]) {
                tests++;
                initialize();
                search(initial);
            }
            return;
        }
        int v=n+j-2, size=edges.size();
        for(int i=0;i<size;i++) {
            auto [x,y]=edges[i];
            edges[i]={x,v};
            edges.emplace_back(v,y);
            edges.emplace_back(v,j);
            enumerate(edges,j+1);
            edges.pop_back(); edges.pop_back();
            edges[i]={x,y};
        }
    }
    void run() {
        for(Mask b=0;b<bit(r);b++) if(admissible[b]&&!attached[b]) masks++;
        vector<Edge> edges={{0,1}};
        enumerate(edges,2);
        int expected=1;
        for(int i=2;i<n;i++) expected*=2*i-3;
        check(shapes==expected && tests==uint64_t(shapes)*masks);
        cout<<spec.name<<" "<<shapes<<" "<<masks<<" "<<tests<<" "
            <<nodes<<" "<<probes<<" "<<deepest<<endl;
    }
};

int main() {
    cout<<"case shapes masks tests nodes probes depth"<<endl;
    for(const auto& item:cases) Verification(item).run();
    cout<<"All states certified."<<endl;
}
\end{verbatim}
\endgroup

\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}